\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Freitas and Gama's (2025) Growing Gap Conjecture Holds for Convex Domains},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[The growing gap conjecture for convex domains]{Freitas and Gama's (2025) Growing Gap Conjecture Holds for Convex Domains}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25661362}{December 26, 2026, 16:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JMRZQ.SLGXT}{mathpreprints.org/JMRZQ.SLGXT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
List the Dirichlet eigenvalues $\lambda_j$ and, when the Neumann spectrum is discrete, the Neumann eigenvalues $\mu_j$ of the Laplacian on a bounded domain in increasing order with multiplicity.
Freitas and Gama conjectured in 2025 that the Neumann index can run ahead of the Dirichlet index by a growing amount $p$ while $\mu_{j+p}\le\lambda_j$ still holds for every $j$: by a constant times $j^{1-1/d}$ on every bounded domain in dimension $d$, with a constant depending only on $d$ (Conjecture 1), and by an absolute constant times $P\sqrt{j/(\pi V)}$ on every convex planar domain of perimeter $P$ and area $V$ (Conjecture 2).
We prove Conjecture 2, and Conjecture 1 for convex domains, both with strict inequality.
More precisely, for every bounded nonempty open convex set of volume $V$ and surface area $P$ in dimension $d\ge2$ and every $j\ge1$ we have $\mu_{j+p}<\lambda_j$ with $p=\lfloor c'_dP(j/V)^{1-1/d}\rfloor$, where $c'_d>0$ depends only on $d$.
The power of $j$ is optimal.
The inequality follows from a bound for the counts on these sets: at every energy $k^2\ge\lambda_1$, $k>0$, the number of Neumann eigenvalues strictly below $k^2$ exceeds the number of Dirichlet eigenvalues at most $k^2$ by at least $c_dPk^{d-1}$, where $c_d>0$ depends only on $d$.
Conjecture 1 for arbitrary bounded domains remains open.
On more general sets the Neumann count is the rank of the spectral projection of the Neumann Laplacian strictly below $k^2$, which may be infinite.
With this count, for each fixed bounded nonempty open set of finite perimeter the difference is at least a positive constant times $k^{d-1}$ at all frequencies $k>0$, with a constant depending on the set.
For fixed $H>0$ and every bounded nonempty open set of volume $V$ between two parallel hyperplanes at distance $H/k$ the difference is at least $c_{d,H}Vk^d$, where $c_{d,H}>0$ depends only on $d$ and $H$.
The proof estimates the trace norm of the plane-wave operator of Safarov by pairing its boundary representation with its volume representation.
Removing directions close to tangency converts this estimate into a lower bound for the number of its positive eigenvalues.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JMRZQ.SLGXT}{mathpreprints.org/JMRZQ.SLGXT} and \href{https://github.com/david44hello/paper_growing_gap_convex_domains/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 16:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25661362}{doi:10.5281/zenodo.25661362} (latest \href{https://doi.org/10.5281/zenodo.25661361}{25661361}) \textperiodcentered{} \href{https://github.com/david44hello/paper_growing_gap_convex_domains/tree/v1}{GitHub v1}
\item \textbf{2026-12-28, 13:40 UTC} --- v2: \href{https://github.com/david44hello/paper_growing_gap_convex_domains/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_growing_gap_convex_domains/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and results}

List the Dirichlet eigenvalues of the Laplacian on a bounded domain in $\mathbb R^d$, $d\ge2$, as
$\lambda_1\le\lambda_2\le\cdots$ and the Neumann eigenvalues as $\mu_1\le\mu_2\le\cdots$, with multiplicity,
whenever the Neumann spectrum is discrete, as it is on convex sets. In the plane $\sqrt{\lambda_j}$ and $\sqrt{\mu_j}$ are, up to a
common factor, the frequencies of a drum with fixed edge and with free edge.
How far can the Neumann index run ahead of the Dirichlet index while the Neumann eigenvalue is still
the smaller one? Write $\omega_m$ for the volume of the unit ball in $\mathbb R^m$. Freitas and Gama \cite[pp.~4--5]{FG}
proposed two answers in 2025, for all $j\ge1$. We call $p$ the shift.
\begin{itemize}[leftmargin=1.5em]
\item \textbf{Conjecture 1.} On every bounded domain in $\mathbb R^d$ we have $\mu_{j+p}\le\lambda_j$ with
$p=\lfloor C_d\frac{d\omega_{d-1}}{2\omega_d^{1-2/d}}\,j^{1-1/d}\rfloor$, where $C_d\in(0,1]$ depends only on $d$.
Furthermore, the power $1-1/d$ cannot be increased.
\item \textbf{Conjecture 2.} On every bounded convex planar domain of perimeter $P$ and area $V$ we have
$\mu_{j+p}\le\lambda_j$ with $p=\lfloor CP\sqrt{j/(\pi V)}\rfloor$, where $C\in(0,1)$ is an absolute constant.
\end{itemize}
We prove Conjecture~2, and we prove Conjecture~1 for convex domains, both with strict inequality.
For arbitrary bounded domains Conjecture~1 remains open.

Throughout, $U\subset\mathbb R^d$ is bounded, open and nonempty,
$d\ge2$. Write $V=|U|$ and $P=|D{\bf1}_U|(\mathbb R^d)$ for
volume and perimeter. Thus $P$ is the total variation of the distributional gradient of the indicator
function of $U$, and $U$ has finite perimeter if $P<\infty$. On convex sets $P$ is surface area.
The Dirichlet and Neumann Laplacians are defined by the energy
form on $H^1_0(U)$ and $H^1(U)$ respectively. List eigenvalues
with multiplicity as above, starting with $\lambda_1>0$ for Dirichlet
and, when the Neumann spectrum is discrete, $\mu_1=0$ for
Neumann. Denote by $N_D^{\le}(E)$ and $N_N^{<}(E)$ the ranks
of the spectral projections of the Dirichlet Laplacian on $[0,E]$ and of the Neumann Laplacian on $[0,E)$.
The latter can be infinite. On bounded convex sets both ranks count eigenvalues with multiplicity. Put
\[
         G_U(k)=N_N^{<}(k^2)-N_D^{\le}(k^2),\qquad k>0.
\]

\begin{theorem}\label{main}
For every bounded nonempty open convex set $U$ in dimension
$d\ge2$ we have
\[
   G_U(k)\ge c_d P k^{d-1}\qquad(k^2\ge\lambda_1,\ k>0).
\]
In particular, for every positive integer $j$,
\[
             \mu_{j+\lfloor c'_d P(j/V)^{1-1/d}\rfloor}<\lambda_j .
\]
Both constants are positive and depend only on dimension.
\end{theorem}

In dimension two take $C=\min(1/2,\sqrt{\pi}\,c'_2)$.
Then $\mu_{j+p}<\lambda_j$ holds with $p=\lfloor CP\sqrt{j/(\pi V)}\rfloor$
for every $j$. This proves Freitas and Gama's Conjecture~2
\cite[pp.~4--5]{FG} with strict inequality. In any dimension,
isoperimetry gives $P\ge d\omega_d^{1/d}V^{1-1/d}$.
Thus on convex sets one can take the shift in their Conjecture~1,
\[
       \left\lfloor C_d
          \frac{d\omega_{d-1}}{2\omega_d^{1-2/d}}\,
                    j^{1-1/d}\right\rfloor ,
\]
with some $0<C_d\le1$. No larger power of $j$ can hold for all $j$, even on the unit cube, see Section~\ref{sec:return}.

\begin{theorem}\label{fixed}
For every bounded nonempty open set $U$ of finite perimeter
in dimension $d\ge2$ there exists $a_U>0$ such that
\[
                    G_U(k)\ge a_U P k^{d-1}\qquad(k>0).
\]
\end{theorem}

This gives the order proposed by Safarov and Filonov
\cite[Remark~4.3]{SF} for the class of finite-perimeter sets.
Their Theorem~2.1 gives two-sided estimates of surface order
asymptotically for smooth boundaries. There both counts are of the eigenvalues strictly below $k^2$. Freitas and Gama
\cite[Theorem~A]{FG} obtained the shift of Conjecture~1 with $C_d=1$ at all indices above a threshold
depending on the domain, if the domain is not a ball and satisfies a nonperiodicity condition on its
billiard orbits. Their Theorem~3.5 is a planar version with the perimeter. At every index, with a constant depending
on the domain, they obtained a shift of the smaller order $j^{1-3/d}$ on bounded Lipschitz domains in
dimension $d\ge4$ \cite[Theorem~2.1]{FG}. Hu, Huang and Zou
\cite[Corollary~1.4]{HHZ} give the sharp leading asymptotic
of the largest shift with strict inequality on each fixed smooth planar domain,
and a shift of order $\sqrt j$ at every index with a constant depending on the domain.
In these results the constant or the threshold depends on the domain. In Theorem~\ref{main} the constant depends only on $d$,
and the bound holds for every $j$.
On convex domains Filonov \cite[Theorem~1.4]{Fil} obtains, with a non-strict comparison,
a shift that is uniform in the index and grows exponentially with the dimension. We make no
claim on the size of our constants as the dimension grows.

\begin{theorem}\label{slab}
Fix $H>0$. For every bounded nonempty open set $U$ in
dimension $d\ge2$ and every $k>0$ such that $U$ lies in a
slab of width $H/k$, that is, between two parallel hyperplanes at this distance,
\[
                        G_U(k)\ge c_{d,H} V k^d ,
\]
where $c_{d,H}>0$ depends only on $d,H$. No perimeter assumption
is needed.
\end{theorem}

For domains in a layer Filonov \cite[Section~3.3, Theorem~3.5 and Lemma~3.21]{Fil} already used pairs of plane
waves with opposite normal frequencies and obtained lower bounds for the shift. Theorem~\ref{slab} gives a bound
proportional to the volume in every dimension $d\ge2$.

We use the plane-wave form of Safarov
\cite[Section~2.3, (2.7)--(2.9)]{Saf} with reversed sign.
Our index comparison \eqref{index} is already his inequality (2.9), after the multiplicity of the Dirichlet
eigenvalue is moved to the left-hand side. We include a direct proof, see also \cite[Lemma~3.1]{Fil}.
New here are the quantitative pairing of the boundary representation with the volume representation of the kernel, the use of
reflection to control short chords, two continuous caps of frequencies with an overlap bound from the heat kernel,
and a uniform choice of boundary pieces after blow-up.
The key estimate is a trace pairing in which the two
frequencies stay away from coincidence and antipodality.
This localizes the pairing in space. Short chords control
the resulting error on convex domains of large inradius.
A separate pair of spherical caps handles all remaining
inradii. For fixed sets of finite perimeter, half-space
limits on the reduced boundary suffice.

After the posting of the initial version, we learned that Perreault~\cite{PerStar} also proved a high-energy version of the growing gap on smooth star-shaped domains. Our proof was found independently, and this paper settles Freitas and Gama's Growing Gap Conjecture for all convex domains at every rank without smoothness, which Perreault's high-energy bounds do not settle. More specifically, for each fixed bounded smooth strictly star-shaped domain in $\mathbb R^d$, $d\ge2$, Perreault~\cite{PerStar} obtains asymptotic Dirichlet and Neumann P\'olya inequalities at high energies, with explicit fractions of the Weyl boundary term (at least one third without periodic-orbit hypotheses). Together, these two bounds imply a growing gap of surface order above a domain-dependent energy threshold on these domains, which need not be convex. Theorem~\ref{main} applies to every bounded convex domain without any smoothness assumption. It gives a strict shift at every rank $j\ge1$, with constants depending only on $d$, thereby settling Conjecture~2 and the convex case of Conjecture~1; it does not, however, give explicit fractions of the boundary term. Theorems~\ref{fixed} and~\ref{slab} also treat arbitrary bounded open sets of finite perimeter at all frequencies, as well as arbitrary bounded open sets in thin slabs.

\section{The plane-wave form}

By dilation take $k=1$. From here on $p$ and $q$ are points of the sphere. Use surface measure $dp$ on the unit
sphere $\mathbb S^{d-1}$, and on its complex $L^2$ space put
\[
 K(p,q)=(1-p\cdot q)\int_U e^{i(q-p)\cdot x}\,dx.
\]
For any measurable subset of the sphere, compression to that
subset preserves the following three properties of $K$.
It is self-adjoint, trace class, and of trace zero. In fact
the volume formula integrates rank-one products with bounded
trace norms and with diagonal sum zero. If $P<\infty$ we have
the additional identity
\[
   K(p,q)=\frac1{2i}\int_{\partial U}
         (q-p)\cdot n_x\,e^{i(q-p)\cdot x}\,dS_x .
\]
In boundary integrals $\partial U$ denotes the reduced boundary,
$dS$ its $(d-1)$-dimensional Hausdorff measure and $n_x$ the
measure-theoretic outer normal. On convex sets these are the
ordinary boundary and normal up to surface null sets.
The second identity follows by Gauss--Green. By De Giorgi's
theorem (see \cite[Theorems~3.10 and 3.13]{DG}) we have
\begin{equation}\label{tangent}
  {\bf1}_{r(U-x)}\longrightarrow{\bf1}_{\{z:n_x\cdot z<0\}}
       \quad\text{in }L^1_{\rm loc}\quad(r\to\infty)
\end{equation}
for surface-almost every reduced boundary point. The boundary formula
integrates two rank-one terms, with sum of trace norms bounded
by a dimensional constant per unit area and zero diagonal
after summation. Henceforth $c_d,C_d$ in estimates may vary
from line to line. They are not the constants of Section~1.

Write $n_+(K)$ for the number of positive eigenvalues of $K$, with multiplicity. If $f$ is a sphere
density and $v(x)=\int e^{ip\cdot x} f(p)\,dp$, then
\[
        \langle f,K f\rangle=\int_U(|v|^2-|\nabla v|^2).
\]
Such waves pair to zero in this form with $H^1_0(U)$ since
$(1+\Delta)v=0$. Take a finite-dimensional space on which $K$ is strictly positive, and add its image
to the span of all Dirichlet eigenfunctions with eigenvalue at most one. The sum is
direct, the wave map is injective on that space, and the form
is nonnegative on the sum. Its orthogonal projection onto the Neumann spectral subspace
strictly below one is injective. Indeed a vector in the kernel
would give equality in the form. Its spectral measure would
be supported at one, and the strictly positive wave component
would have to vanish. The vector itself would thus belong to both the Neumann
and Dirichlet eigenspaces at one. Its zero extension
would solve the free Helmholtz equation on all of $\mathbb R^d$
by the weak Neumann identity, impossible for a nonzero $L^2$
function by Fourier transform. This proves
\begin{equation}\label{index}
                       G_U(1)\ge n_+(K)
\end{equation}
for every bounded nonempty open $U$. The Dirichlet count is
finite by comparison with an enclosing cube.

\subsection{Convex geometry}
Let $R$ be the inradius of a convex $U$. For the first part
of Theorem~\ref{main} at $k=1$ our aim for large $R$ is
\begin{equation}\label{goal}
                             n_+(K)\ge c_d P .
\end{equation}

We recall a few facts about convex domains. Surface area is
monotone by the projection formula, so
\[
 |\partial U\cap B_a(y)|_{d-1}\le C_d a^{d-1}.
\]
Here and below the left side denotes surface measure. Also
$V\le RP\le d V$ by coarea on the inner parallel bodies and
the divergence theorem about an incenter. Finally $U$ is
contained in a slab of width $(d+1)R$. Indeed about an incenter
the support function has minimum $R$ and the minimizing normals
have zero in their convex hull, since strict separation would
permit moving the center to increase the minimum by compactness.
Take a convex combination of at most $d+1$ such normals giving
zero, and one normal of coefficient at least $1/(d+1)$. The
remaining support inequalities give depth at most $dR$ on the
other side along that normal. Thus $\lambda_1\le1$ implies
$R\ge\pi/(d+1)$ by the one-dimensional
Dirichlet inequality across the slab.

\section{Removing directions tangent to the boundary}

For any $U$ of finite perimeter and $0<\delta<1/8$ choose a real even smooth $b_\delta$,
between zero and one, vanishing on $[-\delta,\delta]$
and equal to one for $|t|\ge 2\delta$. Define $K_\delta$
by inserting $b_\delta(p\cdot n_x)b_\delta(q\cdot n_x)$ in
the boundary formula for $K$. For convex $U$ we claim
\begin{equation}\label{trunc}
       \|K-K_\delta\|_1\le C_d\sqrt\delta\,P,\qquad
                   \|K_\delta\|\le C_{d,\delta},
\end{equation}
using the trace norm and operator norm, respectively.
For the first bound split the difference into two terms at each
point of the boundary. Each rank-one product now has one factor
supported on a spherical strip of measure $O_d(\delta)$.

For the second bound, on convex sets, partition the boundary up to a null set according
to the normal, into finitely many measurable pieces with normal
diameter less than $\delta/4$. On one piece $S$, consider the map
from sphere densities to $L^2(S)$ with kernel
\[
              a(p\cdot n_x)e^{ip\cdot x},
            \qquad a(t)=b_\delta(t)\ \text{or}\ t b_\delta(t).
\]
For two distinct points $x,y$ on that piece, both
$|n_x\cdot(x-y)|$ and $|n_y\cdot(x-y)|$ are at most
$\delta |x-y|/4$ by the opposite signs from the support planes.
The kernel of the map times its adjoint is an integral over $p$
with phase $p\cdot(x-y)$. On the support of its amplitude $p$
stays a fixed positive distance depending only on $\delta$ from
both stationary directions $\pm(x-y)/|x-y|$. Repeated integration
by parts on the sphere therefore bounds this kernel by
$C_{d,\delta,m}(1+|x-y|)^{-m}$ for every $m$. Indeed one uses
the spherical gradient of the normalized phase divided by its
squared length, all amplitude derivatives being uniformly bounded.
The area bound on balls and Schur's test give a uniform operator
bound. The part of $K_\delta$ on $S$ is a sum of two products of
these maps and their adjoints. Summing the finite list proves
\eqref{trunc}.

For the large inradius case it suffices now to prove $\|K\|_1\ge c_d P$. In fact
$\Tr K_+=\|K\|_1/2$ by the zero trace. Testing against the positive
spectral projection of $K$ and using \eqref{trunc} gives
\[
       c_d P/2\le C_{d,\delta}n_+(K)+C_d\sqrt\delta\, P .
\]
Choose $\delta$ sufficiently small after fixing $c_d$.

\section{Pairing the boundary with the volume}\label{sec:pair}

Fix $\delta_0=1/16$, put $b=b_{\delta_0}$, and choose a nonnegative
smooth radial $w$ compactly supported in $1<|z|<\sqrt3$, positive
at $|z|=\sqrt2$. For a measurable boundary subset $S$ write
$K_{\delta,S}$ for $K_\delta$ integrated only over $S$.
Consider the test operator
\[
                 B_S(p,q)=w(q-p)K_{\delta_0,S}(p,q).
\]
Inverse Fourier representation of $w$ makes this an integral
of unitary conjugates of $K_{\delta_0,S}$ with integrable
coefficients. Thus $\|B_S\|\le C_d\|K_{\delta_0,S}\|$ with
the cutoffs fixed throughout.

For a unit vector $n$ define a vector field and a scalar kernel
by writing $h=q-p$ and setting
\[
 T(z,n)=\tfrac14\iint e^{ih\cdot z}w(h)(h\cdot n)h\,
                  b(p\cdot n)b(q\cdot n)\,dp\,dq,\qquad
 L(z,n)=-\operatorname{div}_z T(z,n).
\]
Both are real by symmetry and decay faster than any inverse
power of $|z|$, uniformly in $n$. Indeed simultaneous
stationarity on the two spheres would require $p,q$ parallel
or antiparallel, excluded by the support of $w$. The gradient
of the phase normalized by $|z|$ has norm bounded below on
that compact support, so integration by parts applies as before.

Using the boundary formula for $B_S$ and the volume formula
for $K$, the Hilbert--Schmidt pairing becomes
\begin{equation}\label{pair}
 \Tr(KB_S)=\int_S\!\int_{\mathbb R^d}
               L(z,n_x){\bf1}_U(x-z)\,dz\,dS_x .
\end{equation}
Indeed $B_S(p,q)K(q,p)$ has the factor
$(h\cdot n_x)|h|^2/(4i)$ since $1-p\cdot q=|h|^2/2$.
The corresponding half-space integral is
\[
 c_*=\int_{\{z:n\cdot z>0\}} L(z,n)\,dz
                 =\int_{n^\perp} T(z,n)\cdot n\,dz .
\]
The last equality is the divergence theorem. This number
is independent of $n$ and strictly positive. To see the sign put
$n=e_d$ and project $p,q$ onto their first $d-1$ coordinates.
On either hemisphere write $p=(p',\pm\sqrt{1-|p'|^2})$,
with measure $dp'/|p_d|$, and similarly for $q$. The amplitudes
are smooth and compactly supported away from the equators because
of $b$. Fourier inversion in $q'-p'$ evaluates the sum of the four
amplitude integrals at $q'=p'$ with factor $(2\pi)^{d-1}$.
Every contribution is nonnegative by the square of $q_d-p_d$,
and opposite signs give positivity near $|p'|=1/\sqrt2$.

\subsection{Short chords of convex sets}

For convex $U$ take $S=\partial U$ and write $B=B_S$, so that
$\|B\|\le C_d$ by \eqref{trunc}. We claim
\begin{equation}\label{pairconv}
                  |\Tr(KB)-c_*P|\le C_d P/R .
\end{equation}
Write $z=t\theta$ with $t>0$ and $\theta$ on the sphere.
By support planes the indicator in \eqref{pair} is at most
$\mathbf1_{\{n_x\cdot\theta>0\}}$. For any $m$ we have
\[
        |L(t\theta,n)|\le C_{d,m}|n\cdot\theta|(1+t)^{-m}.
\]
Indeed $L$ is odd under reflection of $z$ across $n^\perp$,
by the factor $h\cdot n$ after taking the divergence and
the evenness of $b$. When $|n\cdot\theta|\le1/2$, apply
the mean value theorem from that hyperplane and the same rapid
decay estimate for the first derivatives, since the segment
stays at distance at least $t/2$ from zero. Otherwise the
bound follows by decay alone.

For fixed $\theta$, project $U$ onto $\theta^\perp$, obtaining
$D$, and let $\ell$ be the length of its chords parallel to
$\theta$ on $D$. Where $n_x\cdot\theta>0$, the point $x$
is an upper endpoint, with projection in $D$ up to a null set
since $\partial D$ has zero $(d-1)$-dimensional volume. Projection is one-to-one there, with
area Jacobian $n_x\cdot\theta$. Thus the area formula bounds the integral of
$n_x\cdot\theta$ over the points $x$ with $n_x\cdot\theta>0$ and $x-t\theta\notin U$ by $|\{y\in D:\ell(y)\le t\}|$.
The function $\ell$ is concave by convexity and is at least
$2R$ at the projection $y_0$ of an incenter. For $0<t<2R$ it
therefore exceeds $t$ on
$y_0+(1-t/(2R))(D-y_0)$, since it is positive on $D$.
It follows for all $t>0$ that
\[
       |\{y\in D:\ell(y)\le t\}|\le C_d |D|t/R\le C_d Pt/R.
\]
Integration against $C_{d,m}(1+t)^{-m}t^{d-1}\,dt\,d\theta$
with $m>d+1$ proves \eqref{pairconv}.
Trace duality now gives $\|K\|_1\ge c_d P$ whenever
$R$ exceeds a dimensional threshold $R_0$.

\section{A pair of caps for sets in a slab}

For Theorem~\ref{slab}, scale to $k=1$ and take coordinates
with $0<x_d<H$ throughout $U$. Fix a small $\tau>0$ such that
$2\tau H<1$ and $\tau<1/4$. Take two unit vectors $p_0,q_0$
with the same tangential component and normal components
$-\tau/2,\tau/2$, respectively. Let $C$ be the union of two
small open caps about them with $|p_d|>\tau/4$ on both.
The compression $K_C$ of $K$ to $L^2(C)$ has uniformly bounded
operator norm. Indeed for each height the plane-wave extension
into the transverse plane has squared norm bounded by $C_d/\tau$
times the squared input norm by the hemisphere parametrization
and Plancherel. This also applies to each derivative by multiplying
the density by $i p_j$. Integrate over the slab.

The map $(p,q)\mapsto q-p$ on the caps is a submersion at
$(p_0,q_0)$ since their tangent planes span $\mathbb R^d$.
Thus the pushforward of product surface measure dominates a
positive multiple of Lebesgue measure on a small ball about
$\tau e_d$, by smooth coordinates on a neighborhood of that
pair. Also $1-p\cdot q=|p-q|^2/2$ there is bounded below.
Choose $0<\eta<\tau/2$ sufficiently small. Writing
$\widehat\chi(z)=\int_U e^{iz\cdot x}\,dx$, we have
\[
 \|K_C\|_{\mathrm{HS}}^2\ge c_{d,H}
    \int_{|t-\tau|<\eta}\int_{|z'|<\eta}
                           |\widehat\chi(z',t)|^2\,dz'\,dt .
\]
Take a nonnegative even smooth nonzero function $\psi$ supported
in the tangential ball of radius $\eta/2$. Up to a constant,
$\psi*\psi$ is bounded by the indicator of the ball of radius
$\eta$. Inserting it as weight gives the inner integral a lower
bound by a positive multiple of
\[
          \int_U\int_U \cos(t(x_d-y_d))
                      |\widehat\psi(x'-y')|^2\,dx\,dy .
\]
Here $\cos(t(x_d-y_d))\ge\cos(1)>0$ throughout the slab and
$\widehat\psi$ is bounded away from zero near the origin.
We claim that for all $|z|\le1$,
\[
        |U\cap(U+z)|\ge c_d N_D^{\le}(1).
\]
Indeed each normalized Dirichlet eigenfunction $u_i$ with
eigenvalue at most one, extended by zero, satisfies
$\|u_i-u_i(\cdot-z)\|_2\le|z|\|\nabla u_i\|_2\le1$.
The real part of its inner product with its translate is at
least $1/2$. Sum over an orthonormal family of all these modes
and use Cauchy--Schwarz in the index. The density $\sum_i|u_i|^2$
is at most $e(4\pi)^{-d/2}$ by Dirichlet heat kernel domination
at time one. This proves the claim. Integrating in the
displacement $z=x-y$ near zero now gives
$\|K_C\|_{\rm HS}^2\ge c_{d,H}N_D^{\le}(1)$.
The compression has trace zero. Since its positive index
cannot exceed that of $K$, we obtain
\[
 2\|K_C\|^2 G_U(1)\ge
  2\|K_C\|\,\Tr (K_C)_+\ge\|K_C\|_{\rm HS}^2 .
\]
In this argument we can assume $N_N^{<}(1)<\infty$, the other
case being immediate. Thus $G_U(1)\ge c_{d,H}N_D^{\le}(1)$.

Also $N_N^{<}(1)\ge c_d V$. Indeed evaluate the form
$\int_U(|u|^2-|\nabla u|^2)$ on the waves $e^{ip\cdot x}$,
$|p|<1$, and integrate with measure $dp/(2\pi)^d$.
This gives $V\int_{|p|<1}(1-|p|^2)\,dp/(2\pi)^d$.
By the spectral theorem the form is at most the squared
norm of the projection below one, and Plancherel bounds
the integrated contribution of each orthonormal mode by one.
Combining the two inequalities yields $G_U(1)\ge c_{d,H}V$,
proving Theorem~\ref{slab} by scaling.

For convex sets at unit frequency with $\lambda_1\le1$
and $R\le R_0$ we may take $H=(d+1)R_0$ and have
$V\ge RP/d\ge c_dP$. This proves the remaining count bound
of Theorem~\ref{main}.

\section{Return to the eigenvalues}\label{sec:return}

At $k=\sqrt{\lambda_j}$ scale the domain by $k$ to use the unit
energy bound. The Dirichlet count through $\lambda_j$ is at least
$j$, and $j\le C_d V k^d$ by the bound with the heat kernel of $\mathbb R^d$ at time
$k^{-2}$. At least $j+c_d P k^{d-1}$ Neumann eigenvalues are
strictly smaller than $\lambda_j$. This gives Theorem~\ref{main}
with the claimed indexing, including at multiple eigenvalues.
For the power of $j$ alone the exponent cannot be increased
even on the unit cube. There the closed Dirichlet and Neumann counts are the positive and
nonnegative orthant lattice counts, respectively, and their
difference at a common closed cutoff is $O_d((1+k)^{d-1})$
from the coordinate hyperplanes. Let $j$ be the largest index with $\lambda_j=k^2$.
If $\mu_{j+p}\le\lambda_j$, then $j+p$ is at most the closed Neumann count, so $p=O_d((1+k)^{d-1})$. By the elementary
leading volume law $j$ is of order $k^d$, and thus $p=O_d(j^{1-1/d})$ at these indices.

\section{Fixed sets of finite perimeter}

We prove Theorem~\ref{fixed}. Fix $U$ and use the unit-frequency
operators on $rU$ for $r=k$. Write $K^{(r)}$ for the operator,
$P_r=r^{d-1}P$ and $|S|_{d-1}$ for the area of a boundary piece.
We explain how to retain the operator norm estimate on most
of the reduced boundary, uniformly in $r$.

For any $0<\delta<1/8$ and $\eta>0$, there exists a union $S$
of finitely many disjoint measurable pieces with
$|\partial U\setminus S|_{d-1}\le\eta P$ and
\begin{equation}\label{fixedcut}
   \|K^{(r)}_{\delta,rS}\|\le C_{U,\delta,\eta},\qquad
   \|K^{(r)}-K^{(r)}_{\delta,rS}\|_1
                           \le C_d(\eta+\sqrt\delta)P_r .
\end{equation}
In fact, put $\beta=\delta/4$. On each piece we can arrange
\[
            |n_x\cdot(y-x)|\le\beta |y-x|
               \qquad\text{for every pair }x,y\text{ on it}.
\]
We prove this using only \eqref{tangent}. Choose $\varepsilon>0$ so small that
$\varepsilon(2^d+1)<\omega_d(\beta/2)^d/2$. Outside a set of
area at most $\eta P$, the symmetric difference of $U$ with
the inner tangent half-space at $x$, inside $B_t(x)$, has
volume at most $\varepsilon t^d$ for every $0<t<t_0$, with
$t_0$ uniform on the retained set. This follows by taking
successively smaller upper cutoffs in the limit, testing rational
radii by continuity. If
$h=|x-y|<t_0/2$ and $|n_x\cdot(y-x)|>\beta h$, then
$B_{\beta h/2}(y)\subset B_{2h}(x)$ lies entirely on one side
of the tangent plane at $x$. The half-space at $y$ divides this
ball equally, contradicting the two error bounds. Partition the
retained set into finitely many pieces of diameter less than
$t_0/2$ and normal diameter less than $\beta$.

On each such piece projection perpendicular to a fixed normal
of the piece has Lipschitz inverse with constant at most
$(1-4\beta^2)^{-1/2}$, by the chord estimate. The area in
any ball of radius $a$ is therefore bounded by $C_d a^{d-1}$.
Both estimates persist under dilation. The same integration
by parts and Schur estimate as in \eqref{trunc} prove the
operator bound in \eqref{fixedcut}, with the finite number
of pieces allowed in its constant. The discarded part costs
at most $C_d\eta P_r$ in trace norm by the rank-one formula.
The tangential strip costs at most $C_d\sqrt\delta\,P_r$.

First take $\delta=\delta_0$, $\eta=1/2$, and form $B_{rS}$
on $rU$. Its norm stays bounded. By \eqref{pair},
\[
 \frac{\Tr(K^{(r)} B_{rS})}{r^{d-1}}
  =\int_S\!\int_{\mathbb R^d}L(z,n_x)
                  {\bf1}_{U}(x-z/r)\,dz\,dS_x
    \longrightarrow c_* |S|_{d-1}.
\]
Indeed \eqref{tangent} applies on each fixed ball in $z$,
and the integrable uniform bound on $L$ controls the tail
and permits dominated convergence in $x$. This proves
$\|K^{(r)}\|_1\ge b_U P_r$ with $b_U>0$ for all large $r$.
Now choose new $\delta,\eta$ so small that the trace error
in \eqref{fixedcut} is at most $b_U P_r/4$. Testing against
the positive spectral projection as before yields
$n_+(K^{(r)})\ge c_U P_r$ for large $r$, with $c_U>0$.
For every $r>0$ the continuous kernel $K^{(r)}$ is nonzero
since the Fourier transform of the indicator is nonzero
near zero and the sphere has arbitrarily close distinct points.
Zero trace implies $n_+(K^{(r)})\ge1$, covering bounded $r$
after decreasing the constant. The index comparison then
proves Theorem~\ref{fixed}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}